\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\D}{\mathcal{D}}
\newcommand{\Ci}{\mathcal{C}^{\infty}}
\newcommand{\Cf}{\mathcal{C}^{\infty}_f}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\s}[1]{\mathtt{#1}}
\newcommand{\ov}[1]{\overline{#1}}
\DeclareMathOperator{\rev}{rev}

\title[Unequal letter frequencies in smooth sequences]{Unequal letter frequencies in smooth sequences\\ over two letters of different parity}
\author{Johnny Paglino}
\thanks{Independent. ORCID: \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.}
\date{December 2026}

\begin{document}

\begin{abstract}
A sequence over two positive integers is smooth if one can pass to its sequence
of run lengths again and again without leaving the alphabet. Let $b$ be divisible
by $8$. We construct a smooth sequence over $\{1,b\}$ that is morphic and linearly
recurrent, and in which the letter $b$ has a uniform frequency that is irrational
and less than $1/2$. Exchanging the two letters gives a smooth sequence with the
complementary frequency. Hence the two-sided shift defined by the smooth words over such an alphabet
is neither minimal nor uniquely ergodic, and some smooth
sequences do not contain all smooth words. This refutes, for these alphabets,
conjectures of Cassaigne and Henry about two letters of different parity. The proof
is a table of 24 symbols that can be checked by hand. It needs no computer
calculation.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Definitions}
We use the definitions of Cassaigne and Henry~\cite{CH1,CH2}. An alphabet $\{a,b\}$ of
two integers $1\le a<b$ is \emph{mixed} if $a+b$ is odd. A sequence
$x=x_0x_1x_2\ldots$ over $\{a,b\}$ is \emph{derivable} if all its runs (maximal blocks of
equal letters, the first one included) have lengths in $\{a,b\}$. Its \emph{derivative}
$\D(x)$ is then the sequence of these lengths. The sequence is \emph{smooth} if $\D$ can be
applied for ever. The set of smooth sequences is $\Ci$.

\emph{Smooth words} are finite words, defined by a finite derivative with a rule for the two
end runs; their set is $\Cf$. We use only that every factor of a smooth sequence is a smooth
word \cite[\S1.2.2]{CH2}. The converse also holds \cite[Theorem~1.30]{CH1}.

Let $\cL(x)$ be the set of factors of $x$. The \emph{complement} $\ov x$ is $x$ with the two
letters exchanged. For a word $w$ let $|w|$ be its length and $|w|_b$ the number of its
letters $b$. The letter $b$ has the \emph{uniform frequency} $f$ in $x$ if
$|w|_b/|w|\to f$ as $|w|\to\infty$, uniformly over the factors $w$ of $x$. The sequence $x$ is
\emph{linearly recurrent} if there is a constant $L$ such that every factor of $x$ of length
at least $Ln$ contains all factors of $x$ of length $n$, for every $n\ge1$. It is
\emph{morphic} if it is the image, under a substitution, of a sequence $\theta^\infty(z)$
obtained by iterating a substitution $\theta$ on a symbol $z$.

\subsection{Results}
Let $b=8k$ with an integer $k\ge1$. The proofs use two standard facts about primitive substitutions: their
fixed points are linearly recurrent \cite[Proposition~25]{DHS}, and all symbols have uniform
frequencies in them~\cite{Queffelec}.

\begin{theorem}\label{thm:x}
There is exactly one sequence $x$ over $\{1,b\}$ such that $x$ starts with $b$, $\D(x)$ starts
with $1$, and $\D^2(x)=x$. It is smooth. Moreover:
\begin{itemize}
\item[\textup{(a)}] $x$ is morphic;
\item[\textup{(b)}] $x$ is linearly recurrent, so its number of factors of length $n$ is $O(n)$;
\item[\textup{(c)}] the letter $b$ has a uniform frequency $f_b$ in $x$; it is irrational, and
\[
  \frac{4k-1}{8k-1}<f_b<\frac12 .
\]
\end{itemize}
\end{theorem}

The first decimals of $f_b$ for $b=8,16,24,32$ are
\begin{equation}\label{eq:decimals}
  0.464968565494\ldots,\quad 0.475589812657\ldots,\quad
  0.482105219752\ldots,\quad 0.485989080229\ldots
\end{equation}
These decimals come from an exact computation (Remark~\ref{rem:decimals}). They are not used in
any proof.

\begin{theorem}\label{thm:language}
Let $x$ be the sequence of Theorem~\ref{thm:x}. (Here we use that factors of smooth sequences are smooth words
\cite[\S1.2.2]{CH2}.)
\begin{itemize}
\item[\textup{(a)}] The complement $\ov x$ is smooth, and $b$ has in it the uniform frequency
$1-f_b>1/2$. So $|w|_b/|w|$ has no limit as $|w|\to\infty$, $w\in\Cf$.
\item[\textup{(b)}] Neither of $\cL(x)$ and $\cL(\ov x)$ contains the other. So $x$ does not contain
all smooth words.
\item[\textup{(c)}] Let $X$ be the shift space of all two-sided sequences whose finite factors are
smooth words over $\{1,b\}$. Then $X$ is neither minimal nor uniquely ergodic.
\item[\textup{(d)}] $\cL(x)$ is not closed under reading words backwards.
\end{itemize}
\end{theorem}

\subsection{The conjectures}\label{sec:conj}
Cassaigne and Henry state their conjectures for every mixed alphabet. The alphabets
$\{1,8k\}$ are mixed. The first conjecture is in~\cite{CH1}.
\begin{quote}
\cite[Conjecture~1.16]{CH1}: ``Over mixed alphabets, every smooth sequence $x$ satisfies
$\cL(x)=\Cf$, and in particular $p_x(n)=p_{\Ci}(n)=p_{\Cf}(n)$.''
\end{quote}
Here $p$ is the number of factors, or words, of length $n$. The other two are
in~\cite{CH2}.
\begin{quote}
\cite[Conjecture~1.20]{CH2}: ``Let $\mathcal A=\{a,b\}$ be a mixed alphabet. (i) The language $\Cf$ is
uniformly recurrent. (ii) The language $\Cf$ is uniquely ergodic, and in particular it has
uniform letter frequencies.''
\end{quote}
The paper calls the two parts of this conjecture its two main conjectures.
\cite[Conjecture~1.21]{CH2} lists eight statements about a single smooth sequence $x$ over a mixed
alphabet:
\begin{quote}
(i)~$\cL(x)=\Cf$; (ii)~$x$ is uniformly recurrent; (iii)~$x$ has uniform frequencies;
(iv)~$\cL(x)$ is complement-invariant; (v)~$\cL(x)$ is mirror-invariant;
(vi)~$p_x(n)=\Theta(n^\rho)$ where $\rho:=\log(a+b)/\log\bigl(\frac{a+b}2\bigr)$; (vii)~$x$ is not
linearly recurrent; (viii)~$x$ is not morphic.
\end{quote}

Theorems~\ref{thm:x} and~\ref{thm:language} show that the following are false over
$\{1,b\}$ for every $b$ divisible by $8$:
\begin{itemize}
\item Conjecture~1.16 of~\cite{CH1};
\item both parts of Conjecture~1.20 of~\cite{CH2};
\item parts (i), (iv), (v), (vi), (vii) and (viii) of Conjecture~1.21 of~\cite{CH2}.
\end{itemize}
The reasons are given one by one in Section~\ref{sec:refute}. These statements were conjectured for
all mixed alphabets, so in this generality they are false. They may still hold over other mixed alphabets.

\subsection{What stays open}\label{sec:open}
\begin{itemize}
\item \emph{Other mixed alphabets.} Our examples concern only the alphabets $\{1,8k\}$. In particular they
say nothing about $\{1,b\}$ for even $b$ not divisible by $8$.
Nothing follows for the Kolakoski sequence, which is a smooth sequence over $\{1,2\}$, nor for
the question of Keane~\cite{Keane} whether its letters have frequency $1/2$.
\item \emph{Parts \textup{(ii)} and \textup{(iii)} of Conjecture~1.21} over $\{1,8k\}$: is every smooth
sequence uniformly recurrent, and does it have uniform frequencies? Our $x$ and $\ov x$ have both
properties.
\item \emph{The sequences with $\D(\kappa)=\kappa$} over $\{1,8k\}$. Our $x$ is not one of them. We do
not know their letter frequencies, or whether they contain all smooth words, as Sing~\cite{Sing}
conjectures for mixed alphabets. If one of them does, then by Theorem~\ref{thm:language} it is not
uniformly recurrent and has no uniform letter frequencies.
\item \emph{The number of smooth words.} The estimate $p_{\Cf}(n)=\Theta(n^\rho)$ of
\cite[Conjecture~1.19]{CH1}, which goes back to Sing, is not touched here for mixed alphabets. Its lower bound is a theorem
\cite[Theorem~1.31]{CH1}.
\end{itemize}

\subsection{Earlier work}
Over $\{1,2\}$ Kimberling asked whether the factors of the sequence with $\D(\kappa)=\kappa$ are closed under the
exchange of the two letters. Dekking \cite[Proposition~2]{Dekking} proved that this is equivalent to
containing all smooth words. Sing~\cite{Sing} studied such sequences over general alphabets
$\{a,b\}$. The conjectures of Section~\ref{sec:conj} extend this. The first of them is also
Conjecture~7.0.1 in the thesis of Henry~\cite{Henry}. Shen~\cite{Shen} states a uniformness
conjecture for the sequences with $\D(\kappa)=\kappa$ over mixed alphabets; our result says nothing
about it.

Over two odd or two even letters it is known that smooth sequences do not contain all smooth words and that
some of them are morphic. There every smooth sequence is uniformly recurrent \cite[Theorem~1.36]{CH2}, none contains all smooth words
\cite[Corollary~1.34]{CH2}, and the sequences with $\D(\kappa)=\kappa$ are morphic
\cite[Proposition~1.25]{CH2}. Unequal letter frequencies are known there too. The frequency of
$3$ in the sequence with $\D(\kappa)=\kappa$ that starts with $3$ is about $0.6028$
\cite[\S1.3.2]{CH2}; over $\{1,b\}$ with $b$ odd, Brlek, Jamet and Paquin~\cite{BJP} found the frequency
$1/(\sqrt{2b-1}+1)$ of $b$ in the smallest smooth sequence in lexicographic order; and Jamet, Marcovici, Poirier
and de la Rue~\cite{JMPR,JMPR2} study all frequencies over $\{1,3\}$. Pairs of
sequences that are the derivatives of each other also occur before: over $\{1,b\}$ with $b$ odd, the pair
that starts with $b$ and with $1$ is \cite[Example~1.18]{CH1}; its members do not contain the word $bb$.

New here, to our knowledge, is an example over a mixed alphabet. We found no earlier counterexample to
the conjectures of Section~\ref{sec:conj}. Our search of the literature was not exhaustive.

\subsection{Overview of the proof}\label{sec:idea}
If $\D(x)=y$ and $\D(y)=x$, then $x$ and $y$ describe each other: every letter of $x$ becomes a run
of $y$, and every letter of $y$ becomes a run of $x$. The difficulty is to know which letter
the run consists of. It depends on the parity of the position, and the position is not visible in
the letter. Over a mixed alphabet the parities do not follow a simple rule.

For $b=8k$ we give each letter a finite label that tells which letter its run consists of, and
which labels occur in this run. There are $24$ labelled letters, called symbols. A table
(Section~\ref{sec:table}) gives for each symbol the word of symbols in its run. The table
defines two substitutions $\sigma$ and $\tau$, and iterating $\tau\sigma$ gives a labelled version
$u$ of $x$. One lemma (Lemma~\ref{lem:grammar}) shows that neighbouring runs always consist of
different letters, so that $x$ really has the claimed derivatives. The case $b=8$ is written out in
Section~\ref{sec:example}.

After that $x$ is a coding of a fixed point of a primitive substitution, and its
frequencies come from a $24\times24$ matrix $M$. The largest eigenvalue of $M$ is
$\lambda=1+(b-1)f_b$. A test vector with simple entries shows
$\lambda<(1+b)/2$, which is $f_b<1/2$ (Section~\ref{sec:frequency}). Finally, $x$ and $\ov x$ are two
smooth sequences with different frequencies, and this contradicts the conjectures
(Section~\ref{sec:refute}).

\section{The table}\label{sec:table}

There are $24$ symbols: ten capitals $\s A,\dots,\s J$, which stand for the letter $b$, and fourteen
small letters $\s a,\dots,\s n$, which stand for the letter $1$. Symbols are always printed in
typewriter type. So the symbol $\s b$, which stands for the letter $1$, is not the letter $b=8k$. Let
$\pi$ be the map from symbols to $\{1,b\}$ just described.

Table~\ref{tab:main} gives for each symbol $t$ a word $w(t)$ of symbols, a letter $h(t)\in\{1,b\}$, and
a set $N(t)$ of one or two symbols. All symbols of $w(t)$ stand for the letter $h(t)$.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.08}
\begin{tabular}[t]{cccl}
\hline
$t$ & $w(t)$ & $h(t)$ & $N(t)$\\
\hline
$\s A$ & $\s{abcdabcd}$ & $1$ & $\s C,\s e$\\
$\s B$ & $\s{fghijkle}$ & $1$ & $\s G,\s a$\\
$\s C$ & $\s{CACACACA}$ & $b$ & $\s A,\s d$\\
$\s D$ & $\s{BGBGBGBG}$ & $b$ & $\s J,\s m$\\
$\s E$ & $\s{HIHIHIHI}$ & $b$ & $\s n$\\
$\s F$ & $\s{JDJDJDJD}$ & $b$ & $\s f$\\
$\s G$ & $\s{ACACACAC}$ & $b$ & $\s B,\s l$\\
$\s H$ & $\s{GBGBGBGB}$ & $b$ & $\s I,\s b$\\
$\s I$ & $\s{efghijkl}$ & $1$ & $\s H$\\
$\s J$ & $\s{bcdabcda}$ & $1$ & $\s D,\s c$\\
\hline
\end{tabular}
\hspace{2.5em}
\begin{tabular}[t]{cccl}
\hline
$t$ & $w(t)$ & $h(t)$ & $N(t)$\\
\hline
$\s a$ & $\s A$ & $b$ & $\s A,\s d$\\
$\s b$ & $\s e$ & $1$ & $\s G,\s a$\\
$\s c$ & $\s B$ & $b$ & $\s I,\s b$\\
$\s d$ & $\s a$ & $1$ & $\s D,\s c$\\
$\s e$ & $\s C$ & $b$ & $\s B,\s l$\\
$\s f$ & $\s d$ & $1$ & $\s C,\s e$\\
$\s g$ & $\s D$ & $b$ & $\s f$\\
$\s h$ & $\s m$ & $1$ & $\s g$\\
$\s i$ & $\s E$ & $b$ & $\s h$\\
$\s j$ & $\s n$ & $1$ & $\s i$\\
$\s k$ & $\s F$ & $b$ & $\s j$\\
$\s l$ & $\s f$ & $1$ & $\s k$\\
$\s m$ & $\s b$ & $1$ & $\s E$\\
$\s n$ & $\s c$ & $1$ & $\s F$\\
\hline
\end{tabular}
\medskip
\caption{The $24$ symbols. Capitals stand for $b=8k$, small letters for $1$.}\label{tab:main}
\end{table}

For a capital $t$ put $\sigma(t)=w(t)^k$, the word $w(t)$ written $k$ times. For a small $t$ put
$\sigma(t)=w(t)$. Let $\tau(t)=\rev(\sigma(t))$, where $\rev$ means reading backwards. Both maps are
extended to words and sequences, symbol by symbol. The length is
\begin{equation}\label{eq:length}
  |\sigma(t)|=|\tau(t)|=\pi(t),
\end{equation}
namely $8k=b$ for a capital and $1$ for a small letter.

The word $\tau(\sigma(\s A))$ begins with $\tau(\s a)=\s A$ and is longer than one symbol. So the
words $(\tau\sigma)^n(\s A)$ are beginnings of each other and grow to a sequence $u$. Put $v=\sigma(u)$.
Then
\begin{equation}\label{eq:uv}
  v=\sigma(u),\qquad u=\tau(v).
\end{equation}

The set $N(t)$ lists the possible neighbours of $t$: on its right in $u$, and on its left in $v$.
This is the content of the next lemma.

\begin{lemma}\label{lem:grammar}
If $ss'$ is a factor of $u$, or $s's$ is a factor of $v$, then $s'\in N(s)$ and $h(s)\ne h(s')$.
\end{lemma}

\begin{proof}
The table has three properties. Each is read off entry by entry.
\begin{itemize}
\item[(i)] If $yz$ is a factor of some $\sigma(t)$, then $y\in N(z)$. For a capital $t$ we include
the pair $yz$ of the last and the first symbol of $w(t)$.
\item[(ii)] If $s'\in N(s)$, $y$ is the last symbol of $\sigma(s)$ and $z$ is the first symbol of
$\sigma(s')$, then $y\in N(z)$.
\item[(iii)] If $s'\in N(s)$, then $h(s)\ne h(s')$.
\end{itemize}
For example, $\s B$ has $\s{fg}$ in its word, and $\s f\in N(\s g)$, as (i) says. For (ii) take $s=\s A$ and
$s'=\s C$. Then $y=\s d$ is the last symbol of $\sigma(\s A)$, $z=\s C$ is the first symbol of $\sigma(\s C)$, and
$\s d\in N(\s C)$.

Call a word \emph{$u$-good} if $s'\in N(s)$ for each of its factors $ss'$ of length $2$, and
\emph{$v$-good} if its reversal is $u$-good. So a word is $v$-good if $y\in N(z)$ for each of
its factors $yz$ of length $2$.

If $p$ is $u$-good, then $\sigma(p)$ is $v$-good: use (i) inside the blocks $\sigma(t)$ and (ii) at
their borders. If $q$ is $v$-good, then $\rev(q)$ is $u$-good, so $\sigma(\rev(q))$ is $v$-good.
But $\tau(q)=\rev(\sigma(\rev(q)))$, so $\tau(q)$ is $u$-good.

The word $\s A$ is $u$-good, since it has no factor of length $2$. Hence all words
$(\tau\sigma)^n(\s A)$ are $u$-good and all words $\sigma((\tau\sigma)^n(\s A))$ are $v$-good. Every factor
of $u$ or $v$ of length $2$ lies in such a word. Now use (iii).
\end{proof}

\section{The sequence \texorpdfstring{$x$}{x}}\label{sec:x}

\subsection{Existence}
Put $x=\pi(u)$ and $y=\pi(v)$. In $u=\tau(v_0)\tau(v_1)\ldots$ the block $\tau(v_i)$ consists of
$\pi(v_i)$ symbols, by~\eqref{eq:length}, and they all stand for the letter $h(v_i)$. By
Lemma~\ref{lem:grammar} neighbouring blocks stand for different letters. So these blocks are the
runs of $x$, and $\D(x)=\pi(v)=y$. In the same way $v=\sigma(u)$ gives $\D(y)=\pi(u)=x$. Hence
$\D^2(x)=x$, and $x$ is smooth. It starts with $b$, because $u$ starts with $\s A$. The sequence $y$
starts with $1$, because $v$ starts with $\s a$.

\subsection{Uniqueness}
Let $x,y$ be any sequences over $\{1,b\}$ with $\D(x)=y$, $\D(y)=x$, $x_0=b$ and $y_0=1$. As the first letters are
given, the first $n$ letters of one of them determine the first $n$ runs of the other. As $x_0=b$, from
$n\ge1$ letters of $x$ we get at least $n+b-1$ letters of $y$, and from these at least as many letters of
$x$. So the known beginnings grow without end, and $x$ and $y$ are determined.

\subsection{Morphic and linearly recurrent}\label{sec:primitive}
Let $M$ be the $24\times24$ matrix whose entry $M(t,s)$ is the number of symbols $s$ in $\sigma(t)$. We
show that $M$ is \emph{primitive}, that is, some power of $M$ has only positive entries. Write
$t\to s$ if $s$ occurs in $\sigma(t)$. It is enough that $\s C\to\s C$, which the table shows, and
that every symbol can be reached from every other one along arrows.
\begin{itemize}
\item \emph{$\s A$ reaches every symbol.} It leads to $\s a,\s b,\s c,\s d$; $\s c$ to $\s B$; and $\s B$ to
$\s e,\s f,\s g,\s h,\s i,\s j,\s k,\s l$. Then
$\s e\to\s C$, $\s g\to\s D$, $\s i\to\s E$, $\s k\to\s F$, $\s h\to\s m$, $\s j\to\s n$,
$\s D\to\s G$, $\s E\to\s H$, $\s E\to\s I$ and $\s F\to\s J$.
\item \emph{Every symbol reaches $\s A$.} Directly: $\s a,\s C,\s G$. Then
$\s d,\s J\to\s a$; $\s f\to\s d$; $\s l\to\s f$; $\s F\to\s J$; $\s k\to\s F$; $\s e\to\s C$;
$\s b,\s B,\s I\to\s e$; $\s m\to\s b$; $\s h\to\s m$; $\s c\to\s B$; $\s n\to\s c$; $\s j\to\s n$;
$\s D\to\s G$; $\s g\to\s D$; $\s H\to\s G$; $\s E\to\s H$; $\s i\to\s E$.
\end{itemize}
The matrix of $\tau$ is also $M$. So $\tau\sigma$ is a substitution with the matrix $M^2$, which is
primitive too. Its fixed point $u$ is therefore linearly recurrent \cite[Proposition~25]{DHS}. Hence $x=\pi(u)$
is morphic and linearly recurrent. With the constant $L$ of the definition, a factor of length $Ln$
contains all factors of length $n$, so there are at most $Ln$ of these. This proves (a) and (b) of
Theorem~\ref{thm:x}.

\section{The example \texorpdfstring{$b=8$}{b=8}}\label{sec:example}

Let $k=1$. Then $\sigma(t)=w(t)$ for all symbols, and everything can be followed by hand. The numbers here
illustrate the proof and are not used in it.

\subsection{The first letters}
From $\s A$ we get
\[
  \sigma(\s A)=\s{abcdabcd},\qquad
  \tau(\s{abcdabcd})=\s{AeBaAeBa},
\]
because $\tau(\s a)=\s A$, $\tau(\s b)=\s e$, $\tau(\s c)=\s B$ and $\tau(\s d)=\s a$. So $u$ begins with
$\s{AeBaAeBa}$. Next,
\[
  \sigma(\s{AeBaAeBa})=
  \s{abcdabcd}\ \s C\ \s{fghijkle}\ \s A\ \s{abcdabcd}\ \s C\ \s{fghijkle}\ \s A
\]
is the beginning of $v$. Applying $\tau$ to its first $18$ symbols gives
\[
  u=\s{AeBaAeBa}\ \ \s{ACACACAC}\ \ \s d\,\s D\,\s m\,\s E\,\s n\,\s F\,\s f\,\s C\ \
  \s{dcbadcba}\ \ldots
\]
Here $\s{ACACACAC}=\tau(\s C)$, then come the images $\tau(\s f),\dots,\tau(\s e)$ of one symbol
each, and $\s{dcbadcba}=\tau(\s A)$. Now replace capitals by $8$ and small letters by $1$:
\begin{align*}
  x&=8\,1\,8\,1\,8\,1\,8\,1\ \ 8^8\ \ 1\,8\,1\,8\,1\,8\,1\,8\ \ 1^8\ \ldots,\\
  y&=1^8\ \ 8\ \ 1^8\ \ 8\ \ 1^8\ \ 8\ \ 1^8\ \ 8\ \ldots
\end{align*}
The runs of $x$ have the lengths $1,1,1,1,1,1,1,1,8,1,1,1,1,1,1,1,1,8,\ldots$, and this is $y$. The runs of $y$
have the lengths $8,1,8,1,8,1,8,1,\ldots$, and this is $x$.

\subsection{Why the runs do not merge}
The place in $u$ between $\s a$ and $\s A$, after the first $\s{AeBa}$, shows the lemma at work. The pair
$\s{aA}$ is allowed, as $\s A\in N(\s a)$. Its image under $\sigma$ is $\s A\,\s{abcdabcd}$. The pair at the
border is $\s{Aa}$ in $v$, and $\s A\in N(\s a)$ again. We have $h(\s a)=8$ and $h(\s A)=1$, so
the two runs consist of different letters.

\subsection{The frequency}
For $k=1$ the vector $r$ of Section~\ref{sec:frequency} and the number $\ell=9/2$ give
Table~\ref{tab:eight}. In every row $(Mr)(t)\le\ell\,r(t)$. In the row of $\s A$, for instance,
\[
  (Mr)(\s A)=2\bigl(r(\s a)+r(\s b)+r(\s c)+r(\s d)\bigr)
  =2\Bigl(\frac29+\frac{32}{81}+\frac23+\frac4{81}\Bigr)=\frac83<\frac92 .
\]

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lcccccc}
\hline
$t$ & $\s A,\s J$ & $\s B,\s I$ & $\s C,\s G$ & $\s D,\s H$ & $\s E$ & $\s F$\\
\hline
$r(t)$ & $1$ & $3$ & $8$ & $11$ & $14$ & $12$\\
$(Mr)(t)$ & $8/3$ & $2446/243$ & $36$ & $44$ & $56$ & $48$\\
$\ell\,r(t)$ & $9/2$ & $27/2$ & $36$ & $99/2$ & $63$ & $54$\\
\hline
\end{tabular}
\medskip
\caption{The inequality for $b=8$ in the rows of the capitals; $2446/243\approx10.07$. In the rows of the
small letters both sides are equal.}\label{tab:eight}
\end{table}

So the largest eigenvalue $\lambda$ of $M$ is less than $9/2$, and $f_8=(\lambda-1)/7<1/2$. The
computed values are $\lambda=4.254779958463\ldots$ and $f_8=0.464968565494\ldots$

\section{The frequency}\label{sec:frequency}

\subsection{Frequency and eigenvalue}
In the fixed point $u$ of a primitive substitution every symbol has a positive uniform
frequency~\cite{Queffelec}. Let $\varphi$ be the row vector of these frequencies. It is an eigenvector of $M^2$ for
its largest eigenvalue $\lambda^2$, where $\lambda$ is the largest eigenvalue of $M$. The matrix $M$ has a
positive row eigenvector for $\lambda$. This is also an eigenvector of $M^2$, and the positive eigenvector
of the primitive matrix $M^2$ is unique up to a factor. So it is a multiple of $\varphi$, and
$\varphi M=\lambda\varphi$. The entries of $\varphi$ have the sum $1$, and row $t$ of $M$ has the sum
$\pi(t)$, by~\eqref{eq:length}. Hence, with $f_b$ the frequency of $b$ in $x$,
\begin{equation}\label{eq:lambda}
  \lambda=\sum_t\varphi(t)\pi(t)=1+(b-1)f_b .
\end{equation}

\subsection{The upper bound}
Put
\[
  \ell=\frac{1+b}2=4k+\frac12 .
\]
By~\eqref{eq:lambda}, $f_b<1/2$ is the same as $\lambda<\ell$. Define a positive column vector $r$ by
\begin{gather*}
  r(\s A)=r(\s J)=1,\quad r(\s B)=r(\s I)=3,\quad r(\s C)=r(\s G)=8k,\\
  r(\s D)=r(\s H)=8k+3,\quad r(\s E)=8k+6,\quad r(\s F)=8k+4,
\end{gather*}
and $r(t)=r(\sigma(t))/\ell$ for the small letters $t$, where $\sigma(t)$ is a single symbol. This is a
definition, because the chain $t,\sigma(t),\sigma^2(t),\dots$ of a small letter ends at a capital:
\begin{equation}\label{eq:chains}
\begin{gathered}
  \s l\to\s f\to\s d\to\s a\to\s A,\qquad \s h\to\s m\to\s b\to\s e\to\s C,\qquad
  \s j\to\s n\to\s c\to\s B,\\
  \s g\to\s D,\qquad \s i\to\s E,\qquad \s k\to\s F .
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:test}
For every symbol $t$ we have $(Mr)(t)\le\ell\,r(t)$, with strict inequality for $t=\s A$.
\end{lemma}

\begin{proof}
For small letters there is equality, by definition. The capitals remain. Note that $8k+1=2\ell$.

\emph{$\s C$ and $\s G$.} The sum is $4k(8k+1)=8k\ell$. This is equality.

\emph{$\s D$, $\s H$, $\s E$, $\s F$.} Half of the symbols of $\sigma(t)$ are of one kind and half of another. The sums
are $4k(8k+3)$, $4k(8k+3)$, $4k(8k+6)$ and $4k(8k+4)$, that is, $4k\,r(t)<\ell\,r(t)$.

\emph{$\s A$ and $\s J$.} By~\eqref{eq:chains},
\[
  r(\s a)=\frac1\ell,\qquad r(\s b)=\frac{r(\s e)}\ell=\frac{8k}{\ell^2},\qquad r(\s c)=\frac3\ell,\qquad
  r(\s d)=\frac1{\ell^2}.
\]
The sum of the four is $4/\ell+(8k+1)/\ell^2=6/\ell$. Each of these symbols occurs $2k$ times, so
$(Mr)(t)=12k/\ell<3<\ell=\ell\,r(t)$.

\emph{$\s B$ and $\s I$.} Each of $\s e,\dots,\s l$ occurs $k$ times. The values $r(\s e)$, $r(\s g)$, $r(\s i)$,
$r(\s k)$ are $1/\ell$ times $8k$, $8k+3$, $8k+6$, $8k+4$. Further
\[
  r(\s f)=\frac1{\ell^3},\qquad r(\s l)=\frac1{\ell^4},\qquad r(\s j)=\frac3{\ell^3},\qquad
  r(\s h)=\frac{8k}{\ell^4}.
\]
The sum of the eight is
\[
  \frac{32k+13}\ell+\frac4{\ell^3}+\frac{8k+1}{\ell^4}=8+\frac9\ell+\frac6{\ell^3},
\]
because $32k+13=8\ell+9$. As $k/\ell<1/4$ and $\ell>4$,
\[
  (Mr)(t)=k\Bigl(8+\frac9\ell+\frac6{\ell^3}\Bigr)<8k+\frac94+\frac18<12k+\frac32=3\ell=\ell\,r(t).\qedhere
\]
\end{proof}

All entries of $\varphi$ are positive. So Lemma~\ref{lem:test} gives
$\lambda\,\varphi r=\varphi Mr<\ell\,\varphi r$, and $\lambda<\ell$. This is $f_b<1/2$.

\subsection{The lower bound and irrationality}
As $M$ is primitive, $Mg=\lambda g$ for some column vector $g$ with positive entries. We have
$\sigma(\s C)=(\s{CACACACA})^k$, so row $\s C$ of this equation is
\[
  \lambda g(\s C)=4k\,g(\s C)+4k\,g(\s A).
\]
Hence $\lambda>4k$, and by~\eqref{eq:lambda} $f_b>(4k-1)/(8k-1)$. Together with the upper bound,
$4k<\lambda<4k+\frac12$, so $\lambda$ is not an integer. But $\lambda$ is a root of the characteristic polynomial of
$M$, which has integer coefficients and leading coefficient $1$. A rational root of such a polynomial is an
integer. So $\lambda$ is irrational, and by~\eqref{eq:lambda} $f_b$ is irrational. This completes the
proof of Theorem~\ref{thm:x}. \qed

\begin{remark}\label{rem:decimals}
The decimals in~\eqref{eq:decimals} are computed as follows. For a positive vector $q$ the largest eigenvalue
$\lambda$ lies between the least and the greatest of the quotients $(Mq)(t)/q(t)$. A program takes the
integer vector $q=M^{400}(1,\dots,1)^{\mathsf T}$, computes the quotients as exact fractions, and then
uses~\eqref{eq:lambda}.
\end{remark}

\section{Reading backwards}\label{sec:mirror}

Here we prove part (d) of Theorem~\ref{thm:language}. We give a word that occurs in $x$, while its reversal
does not.

\subsection{Going down four rows}
Consider the five rows
\[
  \D^4(x)=x,\qquad \D^3(x)=y,\qquad \D^2(x)=x,\qquad \D(x)=y,\qquad x .
\]
They are coded by $u,v,u,v,u$. A place between two letters in one row becomes a place between two runs in the
next row, where the two letters become these two runs. So from a place between two letters of the first row we can go
down four times.
At each of the four places we reach, note the letter just right of it. This gives four letters. Suppose that
the place in the first row is just before the symbol $s$ of $u$. By~\eqref{eq:uv} the symbols just right of the places
below are
\[
  s_1=\text{first of }\sigma(s),\qquad s_2=\text{first of }\tau(s_1),\qquad
  s_3=\text{first of }\sigma(s_2),\qquad s_4=\text{first of }\tau(s_3),
\]
and the four letters are $h(s),h(s_1),h(s_2),h(s_3)$.

\begin{lemma}\label{lem:phase}
Before the symbol $\s H$ the four letters are $b,b,b,b$. The four letters $1,1,1,1$ never occur.
\end{lemma}

\begin{proof}
For $s=\s H$ we get $s_1=\s G$, $s_2=\s C$ and $s_3=\s C$, and $h$ is $b$ for all of $\s H,\s G,\s C$. This is the first statement.

Let $h(s)=1$ and $h(s_1)=1$. The symbols $s$ with $h(s)=1$ are
$\s A,\s B,\s I,\s J,\s b,\s d,\s f,\s h,\s j,\s l,\s m,\s n$, and the first symbols $s_1$ of their images are
$\s a,\s f,\s e,\s b,\s e,\s a,\s d,\s m,\s n,\s f,\s b,\s c$. Of these, only $\s f,\s b,\s d,\s m,\s n$ have
$h(s_1)=1$. They give $s_2=\s d,\s e,\s a,\s b,\s c$. Of these, only $\s d$ and $\s b$ have $h(s_2)=1$. They
give $s_3=\s a$ and $s_3=\s e$, and $h(\s a)=h(\s e)=b$.
\end{proof}

\subsection{The word}
For a word $w$ over $\{1,b\}$ and a letter $c$ let $E_c(w)$ be the word that starts with $c$ and has the run
lengths $w$, with one more letter at the end, the first letter of a next run. Put
\[
  L_1=1,\quad R_1=b,\qquad L_{j+1}=E_1(L_j),\quad R_{j+1}=E_b(R_j)\quad(j=1,2,3),\qquad
  B=\rev(L_4)\,R_4 .
\]
For example, $L_2=1b$ and $R_2=b^b1$. For $b=8$ the word $B$ has $67+298=365$ letters.

\emph{$B$ occurs in $x$.} By primitivity $\s H$ occurs infinitely often in $u$. Take a place before an
$\s H$ that is far from the beginning, and go down four rows. At each of the four places the letter on the
right is $b$, by Lemma~\ref{lem:phase}, and the letter on the left is $1$, as the place lies between two runs. We claim
that around the $j$-th place stands $\rev(L_j)R_j$, with $L_j$ to the left, read from right to left, and $R_j$ to the
right. This is clear for $j=1$. If it holds for $j$, then in the next row the runs to the right have the lengths
$R_j$ and start with $b$, and after them comes the first letter of a next run. This is
$R_{j+1}$. The same holds on the left with $L_{j+1}$; there is a further run on the left because the place is far from
the beginning. For $j=4$ we get $B$ in $x$.

\emph{$\rev(B)$ does not occur in $x$.} Suppose that $\rev(B)=\rev(R_4)L_4$ occurs in $x$. Its middle is a
place between a letter $b$ on the left and a letter $1$ on the right, so a place between two runs. All runs of
$L_4$ and $R_4$, except their last letters, are complete runs of $x$, because next to each stands a letter of another run.
So the place comes from a place in $\D(x)$, around which $\rev(R_3)L_3$ stands. In the same way we
find $\rev(R_2)L_2$ in $\D^2(x)$ and $\rev(R_1)L_1=b1$ in $\D^3(x)$. The middle of this $b1$ is a place between
two runs of $\D^3(x)$, so it comes from a place between two letters of $\D^4(x)$, that is, two symbols of
$u$. The four letters of this place are the first letters of $L_1,L_2,L_3,L_4$, which are $1,1,1,1$. This contradicts
Lemma~\ref{lem:phase}. So part (d) of Theorem~\ref{thm:language} is proved.

\section{Proof of Theorem \ref{thm:language}, and the conjectures}\label{sec:refute}

\subsection{Parts (a), (b) and (c)}
(a) The sequences $x$ and $\ov x$ have the same run lengths. So $\D(\ov x)=\D(x)$, and $\ov x$ is smooth. The
frequency of $b$ in $\ov x$ is $1-f_b$. The factors of $x$ and of $\ov x$ are smooth words, and their shares of
letters $b$ tend to two different numbers.

(b) If one of $\cL(x)$, $\cL(\ov x)$ contained the other, then long words of the smaller one would have a share of
letters $b$ close to both $f_b$ and $1-f_b$. This is impossible, as $f_b\ne1-f_b$. As $\cL(\ov x)\subset\Cf$, it
follows that $\cL(x)\ne\Cf$.

(c) Let $Y$ be the set of two-sided sequences whose factors all lie in $\cL(x)$. It is nonempty by
compactness, closed and shift-invariant, and $Y\subset X$. In every sequence in $Y$ the letter $b$ has the
uniform frequency $f_b$. Let $\ov Y$ be the set of the complements of the elements of $Y$. Then $\ov Y\subset X$ has the same
properties with $1-f_b$. So $Y$ and $\ov Y$ are disjoint. Hence $X$ is not minimal. Each of $Y$ and $\ov Y$ carries
an invariant probability measure, so $X$ has at least two. Part (d) was proved in Section~\ref{sec:mirror}. \qed

\subsection{Conjecture 1.20 of \texorpdfstring{\cite{CH2}}{[CH2]}}
The paper~\cite{CH2} does not define these two notions for a language. In part (i) we apply its definition of
uniform recurrence for sequences \cite[\S1.1.1]{CH2} with $\cL(x)$ replaced by $\Cf$. In part (ii) we take unique
ergodicity to refer to the space $X$ of Theorem~\ref{thm:language}(c).
\begin{itemize}
\item \emph{Part \textup{(i)}} then says that each smooth word occurs in every long enough smooth word. In that case $x$
would contain all smooth words, against Theorem~\ref{thm:language}(b).
\item \emph{Part \textup{(ii)}} fails by Theorem~\ref{thm:language}(c). There are also no uniform
letter frequencies, by Theorem~\ref{thm:language}(a).
\end{itemize}

\subsection{Conjecture 1.21 of \texorpdfstring{\cite{CH2}}{[CH2]}}
Our $x$ is a counterexample to six of the eight parts.
\begin{itemize}
\item \emph{Parts \textup{(i)} and \textup{(iv)}:} Theorem~\ref{thm:language}(b).
\item \emph{Part \textup{(v)}:} Theorem~\ref{thm:language}(d).
\item \emph{Part \textup{(vi)}:} here $\rho=\log(1+b)/\log\bigl(\frac{1+b}2\bigr)>1$, but $p_x(n)=O(n)$ by
Theorem~\ref{thm:x}(b).
\item \emph{Part \textup{(vii)}:} Theorem~\ref{thm:x}(b).
\item \emph{Part \textup{(viii)}:} Theorem~\ref{thm:x}(a).
\end{itemize}

\subsection{Conjecture 1.16 of \texorpdfstring{\cite{CH1}}{[CH1]}}
This fails like part (i) of Conjecture~1.21. Two other statements of~\cite{CH1} are affected. Corollary~1.20
there says that no smooth sequence over a mixed alphabet is morphic, if Conjectures~1.16 and~1.19 hold. Over $\{1,8k\}$ the
first hypothesis is false, and so is the conclusion. And the limit $|w|_b/|w|\to1/2$ over smooth words $w$, which
Remark~1.37 there calls ``conjectured over mixed alphabets'', does not exist over $\{1,8k\}$, by
Theorem~\ref{thm:language}(a).

\section{Availability and use of AI}\label{sec:availability}

\emph{Availability.} This paper is a rewritten version of part of a note in the public repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
in the folder \path{results/relatives/mixed-alphabets} (first commit \texttt{e7ac6c6}, dated 23 December 2026,
05:06 UTC). That first version has Theorem~\ref{thm:x} except the lower bound and the irrationality in (c), and
Theorem~\ref{thm:language} with part (d) only for $b=8$, by a computation. Version 1.3 (23 December 2026)
added the lower bound and the irrationality. Version 1.4 (24 December 2026) added the proof of part
(d) for all $b=8k$ that is given here, and results on two-sided smooth sequences that are not part of this paper. The
folder also has programs that check the table, the primitivity of $M$ for $k=1,2$ and
Lemma~\ref{lem:test}, and compute the decimals in~\eqref{eq:decimals}. The proofs do not depend on them.

\emph{Use of AI.} The result was discovered with AI research tools, directed by the author. The text of this paper
was written mainly by AI tools.

\emph{Checks.} The status paragraph of the note reports the following. An earlier proof of Theorem~\ref{thm:x}, with
$48$ symbols, was checked by an independent AI reader. The first version of the note was read by a blind AI reader, who
``checked the proof by hand, and the table and the numbers with a separate program, and found no error in the
mathematics''. The proof of the lower bound and the irrationality was written by one AI reader and
checked by another. The proof of part (d) was found by one AI reader and checked line by line by a second one; these
two readings were not blind. A further, blind AI reader checked that proof line by line and found no gap. Repairs of
wording made after these readings were not all read again. A separate AI referee then checked the present text, found no gap in the mathematics, and suggested clarifications to
the references, the wording and the scope of the formal results. The text was revised accordingly. All these
referees were AI systems, not people. The author has read the abstract and the overview of the proof
(Section~\ref{sec:idea}), and relies on the formal proof described below for the details that it covers. No person has checked the
proof line by line, and there has been no peer review by a journal.

\emph{Formal proof.} The folder \path{lean} of the same repository has a Lean~4 proof of Theorem~\ref{thm:x}, of the decimals in~\eqref{eq:decimals}, and of the
statements on sequences and subsystems behind Theorem~\ref{thm:language}. The step from smooth sequences to the finite smooth words
and to $X$ is not part of it. The main theorems are:
\begin{itemize}
\item \texttt{solution} and \texttt{x\_smooth} in \path{MixRuns.lean} (existence, uniqueness, smoothness);
\item \texttt{x\_morphic}, \texttt{x\_freq}, \texttt{fb\_bounds}, \texttt{fb\_irrational} and
\texttt{decimals\_four} in \path{MixBound.lean}, and \texttt{x\_linrec} and \texttt{x\_complexity} in
\path{MixMatrix.lean} (the rest of Theorem~\ref{thm:x} and the decimals);
\item \texttt{theorem\_two} in \path{MixBound.lean}, \texttt{theorem\_two\_c} in \path{MixSub.lean}, and
\texttt{not\_mirror} in \path{MixMirror.lean} (Theorem~\ref{thm:language});
\item \texttt{not\_order} in \path{MixMirror.lean} (the failure of part (vi) of Conjecture~1.21).
\end{itemize}
According to the records in \path{lean/README.md}, these proofs are checked by Lean's kernel and use only Lean's
three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The Lean compiler is
trusted only for some results of the note that are not in this paper. Not covered is the
definition of smooth words by a finite derivative: the Lean files work with smooth sequences, and with the
two-sided sequences to which $\D$ can be applied for ever in the place of $X$. The comparison with the wording of the
conjectures in Section~\ref{sec:refute} is also not part of the formal proof. The Lean files were written with AI
tools too. A clean rebuild of the whole project has not been done yet: the files were checked in pieces, with parts
of the build reused from earlier runs.

\end{document}